\documentclass[conference,letterpaper]{IEEEtran}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{url}
\usepackage{ifthen}
\usepackage{cite}
\usepackage[cmex10]{amsmath}
\usepackage{amssymb}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\BCR}{\operatorname{BCR}}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}

\newcommand{\rng}{\operatorname{range}}
\definecolor{ink}{RGB}{49,46,48}
\definecolor{accent}{RGB}{153,34,48}
\begin{document}

\title{Two-Receiver Multicast in Undirected Networks}
\author{\IEEEauthorblockN{Sirui Liu$^{1,2}$, Zongpeng Li$^{2,1}$, Baochun Li$^{3}$, and Xiying Fan$^{4}$}
\IEEEauthorblockA{$^{1}$Tsinghua University \qquad $^{2}$Quan Cheng Laboratory\\
$^{3}$University of Toronto \qquad $^{4}$University of Science and Technology Beijing\\
Corresponding author: Zongpeng Li (zongpeng@tsinghua.edu.cn)}}
\maketitle
\setlength{\abovedisplayskip}{4pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{4pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{0pt plus 2pt}
\setlength{\belowdisplayshortskip}{3pt plus 2pt minus 1pt}
\setlength{\textfloatsep}{8pt plus 2pt minus 2pt}

\begin{abstract}
In multicast, one source sends a common message to several receivers. Fractional routing splits the message among trees. Network coding also lets relays combine the parts they receive. The coding advantage is the ratio of the multicast capacity $C$ with network coding to the maximum fractional routing rate $R$.

We study multicast with two receivers in undirected networks. In a connected three-terminal graph with nonnegative edge weights, let $L$ denote the minimum Steiner tree length, $B$ the bidirected cut relaxation (BCR) value, and $S$ the sum of pairwise terminal distances. Agarwal and Charikar showed that $\sup C/R$ equals the BCR integrality gap $\sup L/B$. We prove $B\ge(4L+S)/6$. For fixed $L$ and pairwise distances, the right-hand side is the infimum of $B$ over all realizations. It is attained exactly when $S=2L$. Since $S\ge3L/2$, we obtain $B\ge11L/12$. Together with Vicari's lower bound construction, this gives $12/11$ for both the three-terminal BCR integrality gap and the supremum of the coding advantage. We also prove that no finite network attains this supremum.
\end{abstract}

\section{Introduction}

In \emph{multicast}, a source sends a common message to several receivers. The source and receivers are the terminals. With \emph{fractional routing}, the source splits the message into parts, each copied and forwarded along a tree spanning the terminals~\cite{WCJ}. \emph{Network coding} also lets relays combine the parts they receive~\cite{ACLY,LYC}. The \emph{coding advantage} $C/R$~\cite{LiLi} measures the throughput improvement over routing. Here $C$ is multicast capacity with coding and $R$ is the maximum fractional routing rate. In 2004, Li and Li~\cite[Sec.~VI]{LiLi} proved that routing retains at least half the coding capacity in any undirected network, regardless of its size or receiver count. They asked whether this guarantee could be improved. Routing achieves capacity for one receiver~\cite{LiLi}. With two, one transmission can supply a different missing bit to each. In the butterfly of Fig.~\ref{fig:butterfly}(a), $t_2$ knows $a$ and $t_3$ knows $b$. From the XOR $a+b$ they recover $b$ and $a$, respectively. Here $C=2$ and $R=15/8$~\cite[Fig.~5(b)]{butterfly}.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
term/.style={rectangle,draw=black,fill=white,inner sep=1.5pt,minimum size=13pt},
relay/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=5.5pt},
arc/.style={line width=.67pt,-{Stealth[length=4pt,width=3.5pt]}},
lab/.style={font=\small,inner sep=1.2pt}]
\node[term] (s0) at (0,2.45) {$t_1$};
\node[term] (l0) at (-1.46,0) {$t_2$};
\node[term] (r0) at (1.46,0) {$t_3$};
\node[relay] (a0) at (-1.46,1.58) {};
\node[relay] (b0) at (1.46,1.58) {};
\node[relay] (c0) at (0,1.15) {};
\node[relay] (d0) at (0,0) {};
\foreach \n/\p/\m/\sym in {a/l/left/a,b/r/right/b}{
\draw[arc] (s0) -- node[lab,above] {$\sym$} (\n0);
\draw[arc] (\n0) -- node[lab,\m] {$\sym$} (\p0);
\draw[arc] (\n0) -- node[lab,above] {$\sym$} (c0);
\draw[arc,accent,line width=.94pt] (d0) -- node[lab,above] {$a+b$} (\p0);}
\draw[arc,accent,line width=.94pt] (c0) -- node[lab,right] {$a+b$} (d0);
\node[lab,above] at (0,1.28) {$o$};
\begin{scope}[xshift=4.18cm]
\coordinate (p) at (-.35,2.45);
\coordinate (q) at (-1.7,0);
\coordinate (r) at (1.3,0);
\coordinate (z) at (1.96,.88);
\coordinate (mid) at (.3025,.8325);
\draw[fill=ink!5,line width=.65pt] (p)--(q)--(r)--cycle;
\draw[ink!65,densely dashed,line width=.5pt] (p)--(z)--(r) (q)--(z);
\foreach \a/\b in {p/q,p/r,q/r}{
\path (\a)--coordinate[pos=.5] (h) (\b);
\draw[accent,line width=1.05pt] (mid)--(h);
\node[relay] at (h) {};}
\foreach \a/\i in {p/1,q/2,r/3} \node[term] at (\a) {$e_\i$};
\node[circle,fill=accent,inner sep=2pt] at (mid) {};
\node[lab,left] at (.09,.71) {$x(o)$};
\node[lab,right] at (z) {$0$};
\end{scope}
\node[font=\small] at (0,-.62) {(a) A rate-two code};
\node[font=\small] at (4.25,-.62) {(b) The map $v\mapsto x(v)$};
\end{tikzpicture}
\caption{The undirected butterfly~\cite[Fig.~1]{butterfly}. (a) Both directions share unit capacity on each edge. Arrows show the direction of transmission, and $a+b$ denotes exclusive OR. (b) The map $x$ in Section~\ref{sec:bound} sends the three outer relays to the side midpoints of $\Delta$ and $o$ to the interior of the tetrahedron.}
\label{fig:butterfly}
\end{figure}

The same XOR lets three users on a path agree on a \emph{secret key}. The left pair shares a fair secret bit $a$ and the right pair an independent fair bit $b$. When the middle user announces $a+b$, the rightmost user recovers $a$ using $b$. All three now know $a$, yet an eavesdropper hearing only $a+b$ learns nothing about $a$. Thus $a$ serves as a common secret key. In the noiseless pairwise independent network (PIN) model, each edge represents a uniform secret bit string shared by its endpoints, independently across edges. With trusted helpers, designated users agree on a key kept secret from an eavesdropper who hears all public discussion. On a Steiner tree spanning the users, internal nodes announce XORs of incident bits, producing one secret bit from one bit per edge~\cite{PIN,NN}. Packing such trees without reusing bits gives a noninteractive protocol. Tree packing achieves key capacity for two users~\cite{PIN}. In 2010, Nitinawarat and Narayan~\cite[Thm.~5 and Sec.~V]{NN} proved that it achieves at least half the perfect secret key capacity for any number of users and asked for the best guarantee.

Both problems reduce to $R/C$. Give each edge capacity equal to its number of shared bits and let any user multicast to the others. Sending a bit and generating a key bit on a tree use identical edge resources, so the optimal asymptotic key rate by tree packing is $R$~\cite[Prop.~4]{NN}. Chan~\cite{Chan11,Chan12} proved that unrestricted key capacity equals $C$. Perfect and ordinary secret key capacities coincide here~\cite[Remark~(i) after Thm.~1]{NN}. Multicast with two receivers and key agreement among three users are the first cases in which routing and tree packing can fall short of capacity. Even here the infimum of $R/C$ remained unknown. Tree packing guarantees $R/C\ge3/4$~\cite{Kriesell,AY}, while the equivalence of Agarwal and Charikar~\cite{AC} and Vicari's construction~\cite{Vicari} imply that the infimum is at most $11/12$. We prove that the infimum is exactly $11/12$ and that no finite network attains it. Every finite undirected network with two receivers and $C>0$ satisfies $R/C>11/12$.

Minimum cuts can overestimate capacity. Let $\lambda$ be the minimum capacity of a cut separating the source from a receiver. The message must cross every such cut, so $C\le\lambda$. For two receivers, $R\ge3\lambda/4$~\cite{Kriesell,AY} gives only $C/R\le4/3$. On the unit triangle the packing bound is tight, yet coding offers no improvement since $\lambda=2$ and $R=C=3/2$~\cite[Thm.~2]{butterfly}. Following Agarwal and Charikar~\cite{AC}, we compare the costs of unit-rate multicast. For nonnegative lengths $\ell_e$, choose capacities $u_e$ minimizing $\sum_e\ell_e u_e$ subject to this rate. Routing costs a weighted average of tree lengths, minimized by a shortest Steiner tree of length $L$. For coding, it suffices to split each edge's capacity between directions so that under the same allocation every source-to-receiver cut has forward capacity at least one. The minimum cost $B$ equals the bidirected cut relaxation (BCR) value for Steiner tree~\cite{Wong,GM}. For a fixed graph and terminal set, tree packing duality gives $\sup_u C/R=\sup_\ell L/B$. Thus bounding the cost ratio for all lengths bounds the coding advantage for all capacities.

Determining the BCR integrality gap $\sup L/B$ is a longstanding problem in network design. The first general upper bound below two came in 2024~\cite{BGT}, followed by $1.898$~\cite{PT}. Two terminals give $B=L$, so three terminals are again the first case where a gap can arise. For three terminals, Vicari~\cite[Thms.~1.3 and 2.7]{Vicari} proved that adding degree constraints at nonterminals makes BCR exact. Without them the gap is at least $12/11$. We prove Smith's conjectured upper bound~\cite{Smith}, settling the three-terminal BCR gap at $12/11$. More generally, let $S$ be the sum of the three pairwise terminal distances. We prove the sharp lower bound $B\ge(4L+S)/6$. For fixed $L$ and pairwise distances, the right-hand side is the infimum of $B$ over all realizations. This quantifies the largest possible loss from omitting the degree constraints.

Our proof draws on \emph{three-way cut}, which seeks a cheapest edge set separating three terminals. Two LP relaxations give lower bounds. Every three-way cut meets each terminal path at least once and each Steiner tree spanning the terminals at least twice. Keeping these constraints and relaxing binary edge variables to nonnegative reals gives the tree relaxation~\cite{CR,Cunningham,CCT}. Alternatively, fix the terminals at the corners of a triangle. Finding a minimum three-way cut amounts to assigning the other nodes to corners so as to minimize the cost of edges joining distinct corners. The simplex relaxation~\cite{CKR} allows all points of the closed triangle, represented by three nonnegative coordinates summing to one. Each edge costs its weight times half the $\ell_1$ distance between endpoints. These distances satisfy the tree constraints, so the simplex bound is at least as strong. Cheung, Cunningham, and Tang~\cite[Fig.~1]{CCT} used Cunningham's example~\cite{Cunningham}, the butterfly in Fig.~\ref{fig:butterfly}(a), to show strict inequality.

Karger et al.~\cite{Karger} rounded simplex solutions to cuts by randomly partitioning the triangle among the terminals. The sharp ratio of minimum three-way cut cost to the simplex bound is $12/11$~\cite{CCT,Karger,CT}. For BCR and the tree relaxation, coordinates derived from terminal distances can sum to less than one, as at $x(o)=(1/4,1/4,1/4)$ in Fig.~\ref{fig:butterfly}(b). The triangle partition does not cover such points. We extend the labeling probabilities to the tetrahedron with this triangle as its base, obtaining a nonexpansive map that proves $B\ge(4L+S)/6$. Analyzing equality lets us improve the map on the finite point set of each network, giving $L/B<12/11$ for $B>0$. After normalization and projection, the same map converts feasible solutions of the tree relaxation into feasible solutions of the simplex relaxation. We show that the supremum of the simplex bound divided by the tree bound is also $12/11$.

\section{Model and Main Results}
\label{sec:model}

In a finite undirected graph $G=(V,E)$ with capacities $u_e\ge0$ and terminals $T=\{t_1,t_2,t_3\}$, let $t_1$ multicast to $t_2,t_3$. Then $R(u)$ is the maximum total weight of Steiner trees spanning $T$, subject to the edge capacities $u$.

Allocate arc capacities $a_{vw},a_{wv}\ge0$ with $a_{vw}+a_{wv}\le u_{vw}$. By the multicast theorem~\cite{ACLY,LYC,LLL}, $C(u)$ is the largest $r$ for which one allocation supports a flow of value $r$ from $t_1$ to each receiver separately. Each flow may use the full arc capacities. Linear codes suffice up to closure.

\begin{theorem}\label{thm:adv}
If $C(u)>0$, then $R(u)>11C(u)/12$. Over all such networks,
\begin{equation}\label{eq:main}
\sup_{G,T,u:\,C(u)>0} \frac{C(u)}{R(u)}=\frac{12}{11}.
\end{equation}
The supremum is unchanged for unit edge capacities.
\end{theorem}

In the noiseless PIN above, edge $e$ supplies $u_e$ bits and public discussion is unlimited. Users $T$, assisted by trusted helpers $V\setminus T$, must recover without error a common uniform key independent of the public transcript. Let $C_{\rm SK}$ be the perfect secret key capacity and $R_{\rm ST}$ the optimal asymptotic rate by Steiner tree packing.

\begin{corollary}\label{cor:pin}
If $C_{\rm SK}>0$, then $R_{\rm ST}/C_{\rm SK}>11/12$. The infimum is $11/12$ even with one bit per edge.
\end{corollary}
\begin{IEEEproof}
By~\cite[Thm.~1 and Remark~(i)]{NN} and~\cite{Chan11,Chan12}, $C_{\rm SK}=C(u)$. Since $R_{\rm ST}=R(u)$~\cite[Prop.~4]{NN}, both claims follow from Theorem~\ref{thm:adv}.
\end{IEEEproof}

Nilsson~\cite[Thm.~9]{Nilsson} compares optimal three-user key rates from Bell pairs and private bits. That ratio also has supremum $12/11$, unattained on finite networks.

We also consider routing a multicast at rate $t$ together with independent unicasts at rates $p_{ij}=p_{ji}$, one per pair in either direction. Tree and path loads add.

\begin{theorem}\label{thm:region}
A nonnegative rate vector $(t,p_{12},p_{13},p_{23})$ is routable in \emph{every} network with $C(u)\ge1$ exactly when
\begin{align}
t+\sum_{j\ne i}p_{ij}&\le 1 &&(i=1,2,3),\label{eq:leaves}\\
2t+\sum_{i<j}p_{ij}&\le 11/6. \label{eq:central}
\end{align}
\end{theorem}

For $C(u)>0$ restrict $G$ to the component containing $T$. For lengths $\ell\ge0$ write $d_{ij}=d_\ell(t_i,t_j)$ and $S=\sum_{i<j}d_{ij}$. By the generalized Japanese theorem~\cite{YazdiISIT}, \cite[Thm.~2.2]{Yazdi}, \cite[preprint, Thm.~1]{KY}, the rates are routable if and only if for every $\ell\ge0$,
\begin{equation}\label{eq:packing}
 u\cdot\ell\ \ge\ tL+\sum_{i<j}p_{ij}d_{ij}.
\end{equation}
Homogeneity and continuity extend this to real lengths.

By max-flow min-cut, the BCR constraints make each unit flow separately feasible and conversely. Minimizing $\sum_{vw\in E}\ell_{vw}(a_{vw}+a_{wv})$ over such allocations gives $\BCR(\ell)$, so
\begin{equation}\label{eq:unit}
 C(u)\ge 1\quad\Longrightarrow\quad u\cdot\ell\ge\BCR(\ell).
\end{equation}
Equality holds at a BCR optimum with $u_{vw}=a_{vw}+a_{wv}$. For $t=2/3$ and all $p_{ij}=1/6$, the cost in~\eqref{eq:packing} is $(4L+S)/6$. Thus routing these rates whenever $C(u)\ge1$ is equivalent to~\eqref{eq:price} for all lengths.

\section{A Sharp Bound in Terms of Terminal Distances}
\label{sec:bound}
\begin{theorem}\label{thm:cost}
For a connected graph with nonnegative edge lengths $\ell$, the BCR value $B=\BCR(\ell)$ satisfies
\begin{equation}\label{eq:price}
 B\ \ge\ \frac{4L+S}{6}.
\end{equation}
For each realizable quadruple $(L,d_{12},d_{13},d_{23})$, the right side is the infimum over all realizations. It is attained if and only if $S=2L$.
\end{theorem}

\subsection{Separating the distance parameters}

Put $b=2L-S$ and $\theta_i=d_{ij}+d_{ik}-L$ for distinct $i,j,k$. In a pruned minimum tree the three terminal paths count each edge twice, so $b\ge0$. Two shortest paths from $t_i$ to the other terminals span $T$, so $\theta_i\ge0$. Then
\begin{equation}\label{eq:split}
 L=2b+\sum_i\theta_i,\qquad d_{ij}=b+\theta_i+\theta_j.
\end{equation}
The proposed bound becomes
\begin{equation}\label{eq:splitcost}
 \frac{4L+S}{6}=\frac{11}{6}b+\sum_i\theta_i
 =\frac{11}{12}L+\frac{1}{12}\sum_i\theta_i.
\end{equation}
It suffices to charge the full value of each $\theta_i$ and a fraction $11/12$ of the remaining tree length.

\subsection{A dual bound on the BCR value}

Let $e_i$ be the standard basis and $\one=(1,1,1)$. Reverse both unit flows. In a reference direction $vw$ let $H_e=(0,h_e^2,h_e^3)$ record their signed net flows. All entries lie in $[-a_{vw},a_{wv}]$, so $\rng(H_e):=\max_i H_{e,i}-\min_i H_{e,i}\le a_{vw}+a_{wv}=:a_e$.
Subtract the coordinate mean on each edge. This preserves the range and zero divergence at relays. The terminal divergences (outflow minus inflow) $-e_2-e_3,e_2,e_3$ become $q_i:=e_i-\one/3$ at $t_i$.

Let $\Phi:V\to\R^3$ have constant coordinate sum and satisfy $\norm{\Phi(v)-\Phi(w)}\le\ell_{vw}$ on every edge. If $\sum_i z_i=0$ in three dimensions, then $\sum_i\pos{z_i}=\norm{z}$, where $\pos{r}=\max(r,0)$. Subtracting $\min_i h_i$ from each entry of $h$ leaves $h\cdot z$ unchanged, so $h\cdot z\le\rng(h)\norm{z}$. Summing by parts gives
\begin{align}
 \sum_i q_i\cdot\Phi(t_i)
 &=\sum_{e=vw}H_e\cdot(\Phi(v)-\Phi(w))\notag\\
 &\le\sum_e\ell_e\,\rng(H_e)\le
 \sum_e\ell_e a_e.\label{eq:dual}
\end{align}
Minimizing gives a lower bound on $\BCR(\ell)$.

\subsection{From distances to a potential}

Following the simplex embedding of~\cite{CDV}, let $P$ be a tetrahedron and $\Delta$ its face opposite the origin,
\begin{equation}\label{eq:domain}
 P=\{x\in\R^3_+:\one\cdot x\le1\},\quad
 \Delta=\{x\in P:\one\cdot x=1\}.
\end{equation}

\begin{lemma}\label{lem:map}
For every finite $D\subset P$ containing $e_1,e_2,e_3$, there are $\alpha>11/12$ and a map $F:D\to\R^3$ of constant coordinate sum $\alpha$ such that $F(e_i)=\alpha e_i$ and
\begin{equation}\label{eq:lip}
 \norm{F(x)-F(x')}\le \norm{x-x'}\qquad(x,x'\in D).
\end{equation}
\end{lemma}

Write $d_i(v)$ for the distance to $t_i$. Three shortest paths from $v$ span $T$, so $\sum_i d_i(v)\ge L$. This and $d_i(v)+d_j(v)\ge d_{ij}$ hold also inside edges, since subdivision preserves all four parameters. Set
\begin{equation}\label{eq:coordinates}
\begin{aligned}
 r_i(v)&=\pos{b+\theta_i-d_i(v)},\\
 X_i(v)&=\min\{r_i(v),b\},\qquad z_i(v)=\pos{r_i(v)-b}.
\end{aligned}
\end{equation}
Then $X(v)\in bP$. Indeed, if all $r_i$ are positive, their sum is at most $3b+\sum_i\theta_i-L=b$. If exactly two are positive, their sum is at most $2b+\theta_i+\theta_j-d_{ij}=b$. Otherwise the truncation suffices. Wherever $z_i>0$, we have $X=be_i$ and $z_j=0$ for $j\ne i$.

For example, with $L=2$ and all $d_{ij}=1$, we have $b=1$ and $X_i(v)=x_i(v):=\pos{1-d_i(v)}$. In Fig.~\ref{fig:butterfly}(b) the outer edges have length $1/2$ and those at $o$ length $1/4$. Here $d_{ij}=1$, $L=\min_v\sum_i d_i(v)=2$ and $x(o)=(1/4,1/4,1/4)$.

Along each edge, all $d_i$ are piecewise affine with absolute slopes at most one. Where $z_i>0$, only $z_i$ can vary among $X,z_1,z_2,z_3$. Elsewhere, only $X$ varies. Summing over the pieces of an edge $vw$ gives
\begin{equation}\label{eq:edge}
 \norm{X(v)-X(w)}+\sum_i|z_i(v)-z_i(w)|\le\ell_{vw}.
\end{equation}
This also holds on zero-length edges. For $b>0$ apply Lemma~\ref{lem:map} to $D=\{X(v)/b:v\in V\}$, which contains all $e_i$ since $X(t_i)=be_i$. With $e_4=e_1$, take
\begin{equation}\label{eq:potential}
 \Phi=bF(X/b)+\sum_i z_i(e_i-e_{i+1}),
\end{equation}
omitting the first term when $b=0$. The coordinate sum is constant. Equations~\eqref{eq:lip} and~\eqref{eq:edge} give the required bound on potential differences. Since $z_i(t_j)=\theta_i$ for $i=j$ and zero otherwise, \eqref{eq:dual} gives $\BCR(\ell)\ge 2b\alpha+\sum_i\theta_i$. By~\eqref{eq:splitcost} this proves~\eqref{eq:price}, strictly if $b>0$. If $b=0$ its right side is $L$, attained by orienting a minimum tree away from $t_1$. Thus $\BCR(\ell)>11L/12$ whenever $L>0$.

\section{A Strict Bound on Finite Point Sets}
\label{sec:map}

We prove Lemma~\ref{lem:map} in two steps. First we construct a single nonexpansive map $A$ with $A(e_i)=(11/12)e_i$. Then we increase the coefficient $11/12$ on any given finite set. The key is to locate the segments on which a coordinate of $A$ changes at unit speed.

\subsection{Reducing the domain}

Write $\delta=1-\sum_i x_i$. It suffices to work on the smaller tetrahedron
\begin{equation}\label{eq:small}
 Q=\{x\in P:\min_i x_i\ge\delta\}.
\end{equation}
Indeed, let $\pi_i(x)=\max(x_i,r)$, where $r\ge0$ is the unique solution of $r+\sum_i\max(x_i,r)=1$. Then $\pi$ maps $P$ onto $Q$ and fixes $Q$. Where $k\ge1$ coordinates are raised, $r$ is one minus the sum of the unchanged coordinates, divided by $k+1$. Its gradient has $\ell_1$ norm $(3-k)/(k+1)\le1$. Thus this continuous piecewise affine map is nonexpansive.

For $x\in Q$ put $y_i=x_i+\delta$. This is the largest value of coordinate $i$ among completions of $x$ to a point of $\Delta$ by adding nonnegative mass. We have
\begin{equation}\label{eq:y}
 \sum_i y_i=1+2\delta,\qquad y_j+y_k=1-x_i+\delta\le1
\end{equation}
for distinct $i,j,k$. In particular, at most one $y_i$ can reach $2/3$.

\subsection{Label probabilities}

We adapt the ball cut and the corner cut of Karger et al.~\cite[Sec.~4.1]{Karger}. We retain their mixing probabilities but change the distribution of the threshold vector $\tau$ for the ball cut. The new distribution has support on the entire hexagon, which lets us identify the equality cases.

For the ball cut, chosen with probability $8/11$, take $\tau=(\one+\xi)/3$, where $\xi$ has density $w(\xi)/2$ with respect to $d\xi_1\,d\xi_2$ on
\begin{equation}\label{eq:hexagon}
 \sum_i \xi_i=0,\qquad w(\xi)=\norm{\xi}\le1 .
\end{equation}
Each $\xi_i$ is uniform on $[-1,1]$. Indeed, at $\xi_1=a\in[0,1]$ integration over $-1\le \xi_2\le1-a$ gives marginal density
$\tfrac12(a^2+2\int_a^1 t\,dt)=1/2$.
Symmetry gives the rest. For the corner cut, chosen with probability $3/11$, take $\tau=U\one$ for $U$ uniform on $[2/3,1]$.

Call a label $i$ active if $\tau_i\le y_i$. Choose uniformly among the active labels, or among all three if none is active. For the ball cut at least one label is active since $\sum_i \tau_i=1\le\sum_i y_i$. Write $f_i(y)$ for the probability of label $i$ and set $A(x)=(11/12)f(y)$. Its coordinate sum is $11/12$, and $A(e_i)=(11/12)e_i$.

\subsection{Four directions and their equality cases}

Put $J_{ij}=(11/6)\,\partial f_i/\partial y_j$. A direction $h$ in $x$ gives the direction $g=h-(\sum_i h_i)\one$ in $y$, so the directional derivative of $A$ is $Jg/2$. Every $h$ with $\norm{h}\le1$ is a convex combination of the eight vertices of the unit cube. At those vertices $g$ takes the values $\pm2e_j$ and $\pm2\one$. Thus, to prove that $A$ is nonexpansive, it suffices to show
\begin{equation}\label{eq:four}
 |J_{ij}|\le1,\qquad \left|\sum_j J_{ij}\right|\le1.
\end{equation}
The probabilities are continuous and piecewise polynomial, since the density for the ball cut is piecewise linear and the active sets are cut out by moving lines. We may differentiate inside each region and integrate along segments. On a boundary, the limiting derivatives from either adjacent region agree in tangent directions.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\coordinate (p) at (-.30,2.15);
\draw[draw=ink,line width=.7pt,fill=ink!5] (-1.70,2.15)--(1.70,2.15)--(0,-.80)--cycle;
\draw[accent,line width=1.5pt] (-1.70,2.15)--(1.70,2.15);
\draw[ink,thick,-{Stealth[length=4pt]}] (p)--(-1,.9353);
\draw[ink,thick,-{Stealth[length=4pt]}] (p)--(.7,.4147);
\fill[accent] (p) circle(1.75pt);
\node[above=1pt] at (p) {$(a,r,t)$};
\node[above=1pt] at (1.19,2.15) {$\xi_i=a$};
\node[anchor=east] at (-.93,.72) {$\xi_j=b$};
\node[anchor=west] at (.84,.52) {$\xi_k=c$};
\node at (-.33,1.38) {$t$};
\node at (.52,1.38) {$r$};
\node at (0,-1.10) {(a)};
\end{scope}
\begin{scope}[xshift=4.16cm]
\coordinate (a) at (0,2.21);
\coordinate (b) at (-1.71,-.67);
\coordinate (c) at (1.71,-.67);
\fill[ink!15] (a)--(-.57,1.25)--(.57,1.25)--cycle;
\fill[ink!15] (b)--(-1.14,.29)--(-.57,-.67)--cycle;
\fill[ink!15] (c)--(1.14,.29)--(.57,-.67)--cycle;
\draw[ink,dashed] (-.57,1.25)--(.57,1.25) (-1.14,.29)--(-.57,-.67) (1.14,.29)--(.57,-.67);
\draw[line width=.65pt] (a) node[above] {$e_1$} -- (b) node[left] {$e_2$} -- (c) node[right] {$e_3$} -- cycle;
\draw[accent,line width=1.65pt] (-.57,1.25)--(-1.14,.29) (.57,1.25)--(1.14,.29) (-.57,-.67)--(.57,-.67);
\foreach \x/\y in {-.57/1.25,.57/1.25,-1.14/.29,1.14/.29,-.57/-.67,.57/-.67}
  \fill[accent] (\x,\y) circle (1.45pt);
\node at (0,1.55) {$H_1$};
\node at (-1.14,-.36) {$H_2$};
\node at (1.14,-.36) {$H_3$};
\node[accent] at (-1.34,.93) {$M_{12}$};
\node[accent] at (1.34,.93) {$M_{13}$};
\node[accent] at (0,-.34) {$M_{23}$};
\node at (0,-1.10) {(b)};
\end{scope}
\end{tikzpicture}
\caption{(a) The two projections keep $t$ and $r$ fixed, respectively. (b) On $\Delta$, the shaded corners are $H_i\cap\Delta$. The thick segments $M_{ij}$ include their endpoints.}
\label{fig:pair}
\end{figure}

\emph{All $y_i<2/3$.} First take $\delta>0$. Only the ball cut contributes to the derivative. Given $\tau_i=y_i$, we have $\tau_j+\tau_k<y_j+y_k$, so at least one other label is active. Let $\beta_i$ be the conditional probability that both are active. With one or two labels already active, the new label is selected with probability $1/2$ or $1/3$, and each old probability drops by $1/2$ or $1/6$, respectively. The marginal density and the mixing probability give a factor $(11/6)(8/11)(3/2)=2$, so
\begin{equation}\label{eq:entries}
 J_{ii}=1-\beta_i/3,\qquad
 -1+2\beta_j/3\le J_{ij}\le0\quad(j\ne i).
\end{equation}

In fact, $\beta_i>0$ and $\beta_i\le\beta_j+\beta_k$. To see this, write $(a,b,c)=3(y_i,y_j,y_k)-\one$. The conditional density on the slice $\xi_i=a$ is $w$. The part counted by $\beta_i$ is
\begin{equation}\label{eq:slice}
 (a,r,t),\qquad r+t=-a,\quad r\le b,\quad t\le c.
\end{equation}
Its parameter interval $-a-c\le r\le b$ has positive length since $a+b+c>0$. Each pair of $a,b,c$ sums to at most one by~\eqref{eq:y}, so no side of the hexagon truncates this interval. As $w$ vanishes only at the origin, $\beta_i>0$. Project the slice to the other two sides of the triangle $\xi\le(a,b,c)$ in the plane $\sum \xi_i=0$ as in Fig.~\ref{fig:pair}(a). The images
$(-b-t,b,t)$ and $(-c-r,r,c)$ preserve the integration element $|dr|=|dt|$. Their densities are at least $|t|$ and $|r|$, whose sum dominates $w(a,r,t)$. Integration proves the claim. Hence
\begin{equation}\label{eq:rows}
 -1<-1+\frac{2(\beta_j+\beta_k)-\beta_i}{3}
 \le\sum_r J_{ir}\le J_{ii}<1.
\end{equation}
All bounds in~\eqref{eq:four} are strict.

On $\Delta$ with all $0<y_i<2/3$, the point $\tau=y$ lies in the interior of the hexagon for the ball cut. Each slice through it has positive mass on either side. Thus in the limit $J_{ii}=1$ and $-1<J_{ij}<0$ for $j\ne i$. The row sum lies strictly between $-1$ and $1$. Of the eight cube vertices, only the two giving $g=\pm2e_i$ yield equality in coordinate $i$. Hence equality requires motion along the $y_i$ axis, which is not tangent to $\Delta$.

\emph{One $y_i\ge2/3$.} Label $i$ is always active in the ball cut. In the corner cut, activating $i$ changes the probability vector from $\one/3$ to $e_i$. Multiplying the difference by $(11/6)(3/11)3=3/2$ gives column $i$ of $J$ as $(1,-1/2,-1/2)$ in row order $i,j,k$. For the ball cut, let $\beta_j$ be the conditional probability that $k$ is active given $\tau_j=y_j$, and define $\beta_k$ analogously. Computing the other two columns as above gives
\begin{equation}\label{eq:jacobian}
 J=\begin{pmatrix}
 1&-1+2\beta_j/3&-1+2\beta_k/3\\
 -1/2&1-\beta_j/3&-\beta_k/3\\
 -1/2&-\beta_j/3&1-\beta_k/3
 \end{pmatrix}.
\end{equation}
Since $0\le\beta_j,\beta_k\le1$, this proves~\eqref{eq:four}. The matrix also applies to tangent directions on the boundary $y_i=2/3$. In row $j$ only $J_{jj}$ can attain unit magnitude, so equality requires motion along the $y_j$ axis and $\beta_j=0$. If $y_j+y_k>1/3$, the interval $1/3-y_j<\tau_k<y_k$ has positive conditional mass, so $\beta_j>0$. The same holds with $j,k$ exchanged.

\subsection{Increasing the terminal values}

Suppose $|\Delta A_i|$ equals the $\ell_\infty$ length of a nondegenerate segment. By the triangle inequality, equality holds in coordinate $i$ on every subsegment. The preceding estimates confine such segments to the union of the three regions $H_i=\{x\in Q:y_i\ge2/3\}$ and the closed middle thirds $M_{ij}$ of the sides $e_ie_j$ of $\Delta$ (Fig.~\ref{fig:pair}(b)). Indeed, outside this union all $y_i<2/3$, and on $\Delta$ they are also positive.

To increase the terminal values, we seek a correction whose $i$th coordinate is constant on every segment with equality in coordinate $i$. Write $H=\bigcup_i H_i$ and $M=\bigcup_{i<j}M_{ij}$. Define a vector $v$ of coordinate sum one by
\begin{equation}\label{eq:perturb}
 v(x)=\begin{cases}
 e_i+e_j-e_k & x\in M_{ij},\\
 e_i & x\in H_i\setminus M,\\
 \one/3 & x\notin H\cup M.
 \end{cases}
\end{equation}
To see that $v_s$ stays constant when coordinate $s$ attains equality, it suffices to check where $H_i$ meets $M_{ij}$ at $(y_i,y_j,y_k)=(2/3,1/3,0)$. Only $v_j,v_k$ change there. Equality in either coordinate on a segment in $H_i$ requires motion along its $y$ axis. Decreasing it violates $\sum_r y_r\ge1$, while increasing it gives $y_j+y_k>1/3$, precluding equality. Splitting at the junctions proves the claim.

On $\pi(D)$, replacing $A$ by $A+\varepsilon v$ preserves all tight coordinate differences and changes the rest by at most $2\varepsilon$. Finiteness lets us choose $\varepsilon>0$ with $2\varepsilon$ below every positive slack. Thus $F=(A+\varepsilon v)\circ\pi$ is nonexpansive on $D$, has coordinate sum $\alpha=11/12+\varepsilon$, and satisfies $F(e_i)=\alpha e_i$. This proves Lemma~\ref{lem:map}.\hfill\IEEEQED

\section{Sharpness and Simultaneous Routing}
\label{sec:sharp}

\subsection{Sharpness at prescribed distances}

For integers $m\ge1$, Vicari's simplex instance $\mathrm{SI}_{2,3m}$ has $d_{ij}=6m$ and $L=12m$~\cite[Thm.~3.4 and its proof]{Vicari}. Setting $s=3m$, $\delta=m$ in~\cite[Lem.~3.13]{Vicari} gives a feasible multi balance cut relaxation (MBCR) solution of cost $9m+3m(2m+1)/(3m+1)$ on the simplified instance. This bounds the original BCR value since MBCR and BCR agree and each shortcut expands to a path of equal length~\cite[Thms.~2.1, 2.2, 2.4 and discussion after Def.~3.6]{Vicari}. Dividing lengths by $6m$ gives
\begin{equation}\label{eq:family}
 d_{ij}=1,\quad L=2,\quad
 \BCR(\ell)\le \gamma_m:=\frac{11m+4}{6m+2}.
\end{equation}

Multiply the lengths by $b$ and attach new terminal leaves to the old terminals by edges of lengths $\theta_i$. All three edges are mandatory in a tree, so~\eqref{eq:split} gives exactly the prescribed parameters, even for $b=0$. Assign unit capacity to each new edge, directed inward at the source and outward at the receivers. The resulting BCR solution costs at most
$b\gamma_m+\sum_i\theta_i\to11b/6+\sum_i\theta_i$.
This proves the infimum assertion of Theorem~\ref{thm:cost}.

\subsection{Simultaneous routing}

By~\eqref{eq:split}, the routing cost in~\eqref{eq:packing} has coefficients $2t+\sum_{i<j}p_{ij}$ on $b$ and $t+\sum_{j\ne i}p_{ij}$ on $\theta_i$. Thus~\eqref{eq:leaves}--\eqref{eq:central} bound it by $11b/6+\sum_i\theta_i\le\BCR(\ell)$, proving sufficiency by~\eqref{eq:unit}.

For necessity, a three-leaf star with unit capacities supports unit multicast. Each leaf edge must carry the common message and both pairwise messages incident to that leaf, giving~\eqref{eq:leaves}. On the instance in~\eqref{eq:family}, take an optimal BCR solution and set $u_{vw}=a_{vw}+a_{wv}$. Then $C(u)\ge1$ and $u\cdot\ell\le\gamma_m$. By~\eqref{eq:packing}, $2t+\sum_{i<j}p_{ij}\le\gamma_m$ for all $m$. Taking the limit gives~\eqref{eq:central} and proves Theorem~\ref{thm:region}.

For $C(u)>0$, fractional tree packing duality gives lengths with $L=1$ and $u\cdot\ell=R(u)$. By~\eqref{eq:unit} applied to $u/C(u)$ and Section~\ref{sec:bound},
$R(u)/C(u)\ge\BCR(\ell)>11/12$.

As $C/R\to12/11$, all three distances under these lengths tend to $1/2$. Indeed, $2d_{ij}-1=\theta_i+\theta_j-\theta_k$ by~\eqref{eq:split}, and $\sum_i\theta_i\le12\BCR(\ell)-11\le12R/C-11$ by~\eqref{eq:splitcost}. Hence
\begin{equation}\label{eq:stability}
 \max_{i<j}\left|d_{ij}-\tfrac12\right|
 \le 6\left(\frac RC-\frac{11}{12}\right).
\end{equation}
The factor six is sharp. A unit-capacity star with edge lengths $1,0,0$ has $C=R=1$ and distances $0,1,1$, giving equality.

\subsection{Unit capacities}

Since~\eqref{eq:family} has rational data, choose a rational BCR optimum with common denominator $D$. Replace $vw$ by $D(a_{vw}+a_{wv})$ two-edge paths with distinct new internal vertices. Give each new edge unit capacity and length $\ell_{vw}/2$.

Orient $Da_{vw}$ paths from $v$ to $w$ and the rest in reverse. Both scaled flows are separately feasible, so $C\ge D$. Total edge length is at most $D\gamma_m$. After pruning nonterminal leaves, each routing tree uses only complete paths. Replacing these by the original edges preserves length, so every tree costs at least two. Thus
\begin{equation}\label{eq:limit}
 \frac CR\ge\frac{2D}{D\gamma_m}
 =\frac{12m+4}{11m+4}\longrightarrow\frac{12}{11}.
\end{equation}
This proves Theorem~\ref{thm:adv}.\hfill\IEEEQED

\subsection{Two relaxations of three-way cut}
In~\cite{CCT}, (LP2) minimizes $u\cdot\ell$ for $\ell\ge0$, $d_{ij}\ge1$, $L\ge2$. After pruning, each tree is a wye or a path through the third terminal. In the latter case, two path constraints imply the tree constraint. The simplex formulation of (LP3) minimizes $\sum_{vw}u_{vw}\norm{p_v-p_w}$ for $p_v\in\Delta$, $p_{t_i}=e_i$, since on $\Delta$ this norm gives half the $\ell_1$ distance. Denote the optima by $T_2,T_3$.

For $T_2>0$, take optimal tree lengths and set $x_i(v)=\pos{1-d_i(v)}$. Since $L\ge2$ and $d_{ij}\ge1$, the argument in Section~\ref{sec:bound} gives $x(v)\in P$. Put $y_v=F(x(v))/\alpha$ using Lemma~\ref{lem:map}, and $p_{v,i}=\pos{y_{v,i}-s_v}$ with $s_v$ chosen so $p_v\in\Delta$. This fixes the corners. For $s_v\ge s_w$, $\pos{p_{v,i}-p_{w,i}}\le\pos{y_{v,i}-y_{w,i}}$. Summing gives $\norm{p_v-p_w}\le\norm{y_v-y_w}\le\ell_{vw}/\alpha$, hence $T_3/T_2\le1/\alpha<12/11$. For sharpness, take a BCR optimum in~\eqref{eq:family} and let $u$ sum opposite arc capacities. Then $T_2\le\gamma_m$ and~\eqref{eq:dual} with $\Phi(v)=p_v$ and edge lengths $\norm{p_v-p_w}$ gives $T_3\ge2$. Thus $T_3/T_2\ge2/\gamma_m\to12/11$.

\section{Conclusion}

With two receivers and $C>0$, routing retains more than $11/12$ of multicast capacity. This guarantee is sharp even with unit capacities. It also holds for three users generating a secret key by Steiner tree packing.

\clearpage
\section*{Acknowledgment}
The authors used OpenAI's ChatGPT and Codex to assist with the literature review, the development and verification of the mathematical arguments in Sections~II--V, the preparation of Figs.~\ref{fig:butterfly} and~\ref{fig:pair}, and the drafting and revision of the abstract and main text. The authors take responsibility for the manuscript.

\IEEEtriggeratref{16}

\end{document}